\documentclass[12pt,a4paper]{amsart}
\usepackage[hcentering,textwidth=445.33pt,top=99.5pt,textheight=664pt,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{etoolbox,lmodern,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Mitter conjecture for Euclidean estimation algebras},pdfauthor={Adam Betka},pdfsubject={Nonlinear filtering. MSC 2020 93E11, 60G35, 17B30},pdfkeywords={Mitter conjecture, estimation algebra, nonlinear filtering, multiplier, solvable radical}}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\diver}{div}
\title[The Mitter conjecture]{The Mitter conjecture for\\ Euclidean estimation algebras}
\author{Adam Betka}
\thanks{\textit{Correspondence.} \href{mailto:adambetka2@gmail.com}{\texttt{adambetka2@gmail.com}}\qquad\href{https://adambetka.com/}{\texttt{adambetka.com}}}
\date{}
\subjclass[2020]{Primary 93E11. Secondary 60G35, 17B30}
\keywords{Nonlinear filtering, estimation algebra, multiplier, solvable radical}
\begin{document}
\begin{abstract}
We prove that every multiplier of a finite-dimensional estimation algebra on $\R^n$ is affine, assuming smooth drift and observation functions and identity diffusion covariance. The question arises in tracking a physical system from noisy measurements. When can finitely many variables describe the evolution of the conditional law of the state? The weak Mitter conjecture concerns only the observation functions. For each fixed model, passage to the quotient by the solvable radical reduces the general case to this weak form, without any restriction on rank. A maximum principle argument rules out nonaffine observations.
\end{abstract}
\maketitle
\setlength{\parindent}{0pt}
\setlength{\parskip}{14pt plus 1pt minus 2pt}
\AtBeginEnvironment{proof}{\setlength{\parskip}{9pt plus 1pt minus 2pt}}
\section{Introduction}
\subsection{Statement of the main results}
In the problem of nonlinear filtering one observes a process $Y_t$ coupled to an unobserved state $X_t$ by the equations
\[
 dX_t=f(X_t)\,dt+dW_t,\qquad dY_t=h(X_t)\,dt+dV_t,
\]
where $W$ and $V$ are independent standard Brownian motions in $\R^n$ and $\R^m$, respectively. The object is to recover the conditional law of $X_t$ from the observations up to time $t$. Of particular interest is the case in which one can do this by evolving a fixed finite number of quantities as the observations arrive.

To formulate the algebraic question suggested by this problem, let $f\colon\R^n\to\R^n$ and $h\colon\R^n\to\R^m$ be arbitrary smooth maps. The operators on $C^\infty(\R^n,\R)$ that occur in the Stratonovich form of the Duncan--Mortensen--Zakai equation for the unnormalized conditional density \cite[(2)--(3)]{JKS} are
\[
 L=\tfrac12\Delta-f\cdot\nabla-\diver f-\tfrac12\sum_{j=1}^m h_j^2,
 \qquad M_{h_j}\varphi=h_j\varphi .
\]
We denote by $E$ the real Lie algebra generated by $L,M_{h_1},\ldots,M_{h_m}$ under the bracket $[A,B]=AB-BA$. This is the \emph{estimation algebra} of the model. We shall identify $g$ with the operator $M_g$ of multiplication by $g$, calling $g$ a \emph{multiplier} of $E$ if $M_g\in E$ (in which case $g=M_g1$ is automatically smooth).

\begin{theorem}[Mitter conjecture, {\cite[Conjecture 2.1]{JKS}}]\label{main}
If $\dim E<\infty$ and $M_g\in E$, then $g(x)=a\cdot x+b$ on $\R^n$ for some $a\in\R^n$ and $b\in\R$.
\end{theorem}

In the terminology of \cite[Definitions 2.5--2.6]{JKS}, the quadratic rank of $E$ is thus zero, regardless of its linear rank. In particular, to rule out finite-dimensional closure it suffices to produce a single nonaffine multiplier by taking commutators, although this leaves open the possibility of other realizations of the filter.

The special case in which $g$ is one of the $h_j$ is usually referred to as the weak Mitter conjecture \cite[Conjecture 4.1]{JKS}. This was established at maximal rank by Chen and Yau \cite[Theorem~5.2]{CY}, at rank three in dimension four by Jiao and Yau \cite[Theorem~5.20]{JY}, and at arbitrary rank by Zixuan He \cite[Theorem~1]{He}.

At first sight one might hope to deduce the general conjecture simply by adjoining $g$ to the list of observations. The difficulty is that, although $M_g$ already belongs to $E$, the operator $L$ would then be replaced by $L-g^2/2$, and there is no reason for the new algebra to be finite dimensional. Indeed, it is precisely the quartic term contributed to $L$ by a quadratic observation that enters the estimate in \cite[(9)]{He}. Our main reduction takes place entirely within the original algebra.

\begin{theorem}\label{reduction}
For each model with $\dim E<\infty$, the following are equivalent.
\begin{enumerate}
\item[\textup{(i)}] Each observation $h_j$ is affine.
\item[\textup{(ii)}] Every multiplier of $E$ is affine.
\end{enumerate}
\end{theorem}

As the observation functions are themselves multipliers, only the implication \textup{(i)}$\Rightarrow$\textup{(ii)} requires proof. We establish this implication in Section~\ref{generation} without changing either $f$ or $h$, thus obtaining, on quantifying over the models, the equivalence of the weak and strong Mitter conjectures \cite[Conjectures 4.1 and 2.1]{JKS}.

\subsection{Outline of the proof}
To see where the hypothesis that the indicated operators \emph{generate} $E$ enters the argument, consider the one-dimensional example $f=0$, $h=x$. From $[L,x]=\partial_x$, $[L,\partial_x]=x$ and $[\partial_x,x]=1$ we obtain
\[
 E=\operatorname{span}_{\R}\{1,x,\partial_x,L\}
 \ \subsetneq\ \operatorname{span}_{\R}\{1,x,\partial_x,x^2,x\partial_x,\partial_x^2\}.
\]
Both spaces are finite-dimensional Lie algebras containing the prescribed generators, yet the larger one contains the quadratic multiplier $x^2$. In fact $x^2$ and $\partial_x^2$ generate a copy of $\mathfrak{sl}_2$ in this larger algebra.

The point of Section~2 is that this last phenomenon is quite general. Any nonaffine multiplier gives rise to a copy of $\mathfrak{sl}_2$, which, being simple and nonabelian, survives passage to the quotient by the solvable radical. We shall see in Sections~3 and~4 that if the observations are affine, the algebra they generate together with $L$ cannot contain such a triple. This proves Theorem~\ref{reduction} and leaves us with the observation case, for which we give a maximum principle argument in Section~\ref{obs}.

\section{The triple associated with a quadratic multiplier}
Suppose henceforth that $E$ is finite dimensional. We recall the argument for Ocone's degree bound \cite[Theorem 2.11]{JKS}. Choose $d$ larger than the orders of the differential operators in a basis of $E$. For any multiplier $g$ of $E$, the symbol of order $d$ of $(\ad L)^d g$ is $(p\cdot\nabla_x)^d g$ and hence vanishes. Taylor's formula on lines now shows that $g$ is a polynomial of degree less than $d$. For any two multipliers we have
\begin{equation}\label{pair}
 [[L,g],k]=\nabla g\cdot\nabla k ,
\end{equation}
so that if $g$ has degree $\ell>2$, then $|\nabla g|^2$ is a multiplier of degree $2\ell-2>\ell$. Iteration would contradict the common bound.

Suppose that $g$ is a nonaffine multiplier. In orthonormal coordinates write $g=\sum_i(d_ix_i^2/2+b_ix_i)+c$. Starting with $|\nabla g|^2$, successive applications of $[[L,g],\,\cdot\,]$ multiply the coefficient of $(d_ix_i+b_i)^2$ by $2d_i$. Interpolation at the distinct $2d_i$ isolates any nonzero eigenvalue $\lambda$. Thus
\[
 e=\tfrac12\sum_{d_i=\lambda}(x_i+b_i/\lambda)^2\in E .
\]
After translation write $x=(y,z)$ and $e=|y|^2/2$, where $r=\dim y>0$. These changes preserve the form of $L$. He \cite[\S\S2--3 and Appendix B]{He} also uses this projection, the conjugation below and doubling of orders for components of the filtering operator. Here we need an order bound for arbitrary highest weight vectors.

To make the commutator with $e$ act by dilations up to a scalar, we first remove the radial part of the drift in the $y$ variables. For this purpose we conjugate each $P$ to $\rho^{-1}P\rho$, where
\[
 \rho=\exp\left(\int_0^1 y\cdot f_y(ty,z)\,dt\right).
\]
Here $f_y$ denotes the $y$ component of $f$. Since conjugation fixes every multiplier, we continue to denote the conjugated operator and algebra by $L$ and $E$. We have
\[
 H=[L,e]=y\cdot\nabla_y+r/2,\qquad [H,e]=2e ,
\]
since $y\cdot\nabla_y\log\rho=y\cdot f_y$. Put $D=\ad H$, $N=\ad e$ and $Y=DL/2$. We have $NY=H$, and $Y$ has principal part $-\Delta_y/2$. Consequently $(D+2)Y$ lies in $\ker N$ and has order at most one.

The only obstruction to taking $Y$ as the third member of the triple is that it need not have weight $-2$. To correct $Y$ without disturbing the relation $NY=H$, it suffices to invert $D+2$ on the elements of $\ker N$ of order at most one. To this end put $V_k=\ker N\cap\operatorname{im} N^k$ and observe that for $v=N^ku\in V_k$, commuting $\ad Y$ past $N^{k+1}$ gives
\[
 (k+1)(D-k)v=N^{k+1}[Y,u].
\]
Thus $(D-k)V_k\subset V_{k+1}$, and $V_k=0$ for large $k$ since $N$ lowers order. The only possible eigenvalues of $D$ on $\ker N$ are therefore nonnegative integers. In particular $D+2$ is invertible on the $D$-invariant subspace of $\ker N$ of order at most one. Subtracting the preimage of $(D+2)Y$ from $Y$ gives $F$ with
\[
 [e,F]=H,\qquad [H,F]=-2F,\qquad F=-\tfrac12\Delta_y+\text{terms of order at most one}.
\]

Under the adjoint action of this triple, a highest weight vector of weight $w$ is an element $P$ with $NP=0$ and $DP=wP$.

\begin{lemma}\label{order}
Every highest weight vector of weight at least two is a multiplier, and no highest weight exceeds two.
\end{lemma}
\begin{proof}
Suppose that $P$ is a highest weight vector of weight $w\ge2$ and order $d>0$. The reason for the threshold $2$ is that the operation $P\mapsto[[F,P],P]$ changes the weight to $2w-2$, which is again at least two. We shall show that it also doubles the order.

Write $A(x,p)$ for the principal symbol of $P$, with $p=(\xi,\eta)$ dual to $(y,z)$, and put $G=\xi\cdot\partial_y A$. With the convention $\{U,V\}=U_p\cdot V_x-U_x\cdot V_p$, the symbol of order $2d$ of $[[F,P],P]$ is $-\{G,A\}$. Taking principal symbols in $NP=0$ and $N[F,P]=wP$, we obtain
\[
 y\cdot\partial_\xi A=0,\qquad y\cdot\partial_\xi G=wA .
\]
If $\{G,A\}$ vanished, we could discard the transverse part of the bracket by retaining only the terms of lowest $\xi$-degree. Indeed, writing $A_0$ for the lowest nonzero homogeneous part in $\xi$ and $G_0=\xi\cdot\partial_y A_0$, we still have the two displayed identities for $A_0,G_0$, so in particular $G_0\ne0$. As differentiation in the transverse variables preserves $\xi$-degree, the lowest possible degree in the bracket comes entirely from the $(y,\xi)$ variables, giving $\{G_0,A_0\}_{y,\xi}=0$. But for sufficiently large $K$ the function
\[
 G_0^2(K-|x|^2-|p|^2)
\]
has a positive interior maximum on the closed ball. At this point its $(y,\xi)$ bracket with $A_0$ must vanish, whereas the product rule and $y\cdot\partial_\xi A_0=0$ give $-2G_0^3\ne0$.

Thus $[[F,P],P]$ has order $2d$ and, since $N[F,P]=wP$, is again killed by $N$. Iterating this construction contradicts the uniform bound on the orders of elements of $E$. It remains only to observe that on multipliers $D$ acts as $y\cdot\nabla_y$, so that Ocone's degree bound precludes any weight greater than two.
\end{proof}

Since $[e,L+F]=0$, the decomposition of $E$ into irreducible $\mathfrak{sl}_2$-modules gives
\begin{equation}\label{split}
 L=C+B+Q-F ,
\end{equation}
where $C,B,Q$ are highest weight vectors of weights $0,1,2$, respectively. In particular $[C,F]=0$ and $Q$ is a multiplier. Since $L+F$ has second-order part $\Delta_z/2$ of weight zero, $B$ has order at most one and the second-order part of $C$ is $\Delta_z/2$.

For a gradient drift this already excludes a nonaffine multiplier, since a finite-dimensional exact estimation algebra is solvable \cite[Theorem 5]{DTWY} and hence cannot contain $\mathfrak{sl}_2$. Kang, Dong and Yau \cite[\S2.2, Theorem 5 and Appendix A]{KDY} determine the multipliers under another set of hypotheses. Their condition (H2) says that operators of order at most one in $E$ have scalar commutators. Applied to $[L,g]$ and $g$, it makes $|\nabla g|^2$ constant by \eqref{pair}, which also suffices to exclude a quadratic term.

\section{Linear multipliers in the solvable radical}
We now assume that the observations are affine and that $E$ contains a nonaffine multiplier. Among all orthonormal affine coordinate systems for which $e=|y|^2/2$ belongs to $E$, choose one with $\dim y$ maximal. Then every multiplier independent of $y$ is affine. Otherwise the construction of Section~2 applied in the $z$ variables would give a second sum of squares which we could add to $e$, contrary to maximality.

If $g$ is a multiplier, so is $g(0,z)$, since the latter is $(D-1)(D-2)g/2$ by the degree bound. In particular, if $Dg=g$, then $g=a(z)\cdot y$ with $a$ affine, and restricting $|\nabla g|^2$ to $y=0$ shows that $|a(z)|^2$ is affine. Thus $a$ is constant.

Let $I$ be the solvable radical of $E$ and $J$ the highest weight space of weight two. By Lemma~\ref{order} every element of $J$ is a homogeneous quadratic in $y$ alone.

\begin{lemma}\label{rad}
Every $X=a\cdot y$ in $E$ belongs to $I$.
\end{lemma}
\begin{proof}
We first record a fact about commutators with a quadratic polynomial $k$. If $[P,k]$ is a multiplier, it vanishes at every critical point $x_0$ of $k$. For $P$ of order one this follows at once from the chain rule, but here we have no such bound on the order of $P$. The useful observation is that evaluation at $x_0$ extends from multipliers to a linear functional on differential operators by setting
\[
 \tau\left(\sum b_\alpha\partial^\alpha\right)
 =\sum(-1/2)^{|\alpha|}\partial^\alpha b_\alpha(x_0).
\]
To see why this choice of coefficients is useful, write $[U,V]_+=UV+VU$ and observe that
\[
 [\partial_i,b\partial^\alpha]_+
 =2b\partial^{\alpha+e_i}+(\partial_i b)\partial^\alpha .
\]
The two terms on the right cancel on applying $\tau$, and the same identity shows by induction on the order that the multipliers and the anticommutators $[\partial_i,P]_+$ span all differential operators. If $\ell$ is affine and vanishes at $x_0$, it follows that $\tau([P,\ell]_+)=0$ for every $P$. Indeed this is immediate for multipliers, and for the remaining spanning elements we can interchange the two anticommutators, since $[\partial_i,\ell]$ is scalar. Applying the same argument to the commutator with $k$, we find that
\[
 [[\partial_i,P]_+,k]=[\partial_i,[P,k]]_++[P,\partial_i k]_+
\]
is annihilated by $\tau$, since $\partial_i k$ is affine and vanishes at $x_0$. As multipliers commute with $k$, this proves $\tau([P,k])=0$ for every $P$, which is the desired assertion when $[P,k]$ is a multiplier.

To apply this fact, let $P$ be a highest weight vector of weight one. The point is that we can vary $k$ so as to move its critical points while keeping $[P,k]$ fixed. Indeed, $s=[X,P]\in J$, while $[P,J]=0$ because there is no highest weight three. If the Hessian of $s$ has a nonzero eigenvalue $\mu$ with spectral projection $V$, interpolation gives $|Vy|^2/2\in J$. Since
\[
 [P,e+t|Vy|^2/2-X]=s,
\]
we have $s(y)=0$ whenever $(1+tV)y=a$. Taking first $t=0$ and then $t=1$, we obtain $s(a)=s(a-Va/2)=0$, so that $3\mu|Va|^2/8=0$ and hence $Va=0$. We may therefore take $t=-1$, for which the set of critical points now contains the entire affine space $a+\operatorname{im}V$. This is impossible, since for any unit vector $u$ in the image of $V$ we have $s(a+u)+s(a-u)-2s(a)=\mu\ne0$. Thus $[X,P]=0$ for every such $P$.

By invariance of the Killing form $\kappa$, the only weight space that can pair nontrivially with $X$ is that of weight $-1$. Every vector of that weight is $[F,P]$ for a highest vector $P$ of weight one, by Lemma~\ref{order} and the decomposition into irreducibles. But $\kappa(X,[F,P])=\kappa([P,X],F)=0$. Thus $X$ lies in the kernel of $\kappa$, which is contained in $I$ by Cartan's criterion.
\end{proof}

\section{Generation modulo the radical}\label{generation}
Let $W$ denote the space of highest weight vectors of weight one and order at most one, so that in particular $B\in W$. As $C$ commutes with the triple, taking the bracket with $C$ preserves the highest weight condition and the weight. The difficulty is that $C$ has second-order part $\Delta_z/2$, so that $[C,P]$ could a priori have order two even when $P\in W$.

\begin{lemma}\label{trans}
$[C,W]\subset W$.
\end{lemma}
\begin{proof}
If $P\in W$ has first-order symbol $A=p(y,z)\cdot\xi+b(y,z)\cdot\eta$, the relation $[e,P]=0$ implies $y\cdot p=0$. The second-order symbol of $[C,P]$ is $G=\eta\cdot\partial_z A$. Since $[[C,P],P]\in J$, we have $\{G,A\}=0$. Setting $\eta=0$ in this identity yields $|\nabla_z(p\cdot\xi)|^2=0$, so $G=\eta\cdot(D_z b)\eta$ is independent of $\xi$.

If $G$ is not identically zero, choose $K$ so that $Y=K-|y|^2$ is positive at a point where $G\ne0$. Put $Z=1-|z|^2/R^2$ and let
\[
 M=\max_{Y,Z\ge0,\ |\eta|=1}|G|YZ^4 .
\]
Evaluating at the chosen point after normalizing $\eta$, we see that $M$ is bounded away from zero as $R\to\infty$. To remove the constraint $|\eta|=1$ before differentiating, let $c$ be the value of $GYZ^4$ at a maximizer. Since $|c|=M$ and $|G|YZ^4\le M|\eta|^2$ by homogeneity, the function $cGYZ^4-c^2|\eta|^2$ has a local maximum of zero there with respect to all variables. Taking its bracket with $A$ and using $\{G,A\}=\{Y,A\}=0$, $\{Z,A\}=2z\cdot b/R^2$ and $\{|\eta|^2,A\}=2G$ gives, at this point,
\begin{equation}\label{peak}
 M=4R^{-2}|z\cdot b(y,z)|\,YZ^3.
\end{equation}
We have made no growth assumption on $b$ as $|z|\to\infty$. To use \eqref{peak} we exploit the fact that the radial derivative of $z\cdot b(y,tz)$ is controlled by the very symbol we are estimating. Indeed, setting $a=|z|^2/R^2<1$, we have for $0\le t\le1$
\[
 Y\left|\frac{d}{dt}\big(z\cdot b(y,tz)\big)\right|
 =Y|G(y,tz,0,z)|\le M|z|^2(1-at^2)^{-4}.
\]
The important point in integrating this estimate is to retain a coefficient strictly less than one in front of $M$ in \eqref{peak}. For this purpose put $U(a)=1-35a/24+5a^2/8$ and note that
\[
 \frac{d}{dt}\frac{tU(at^2)}{(1-at^2)^3}
 =\frac{1+\tfrac58at^2(1-at^2)^2}{(1-at^2)^4}.
\]
Integrating from $0$ to $1$ and using $Z=1-a$, we obtain $YZ^3|z\cdot(b(y,z)-b(y,0))|\le M|z|^2U(a)$. Since
\[
 \tfrac78-4aU(a)=(a-\tfrac12)^2(\tfrac{10}3-\tfrac52 a)+\tfrac{1-a}{24}\ge0
 \qquad(0\le a\le1),
\]
 \eqref{peak} yields
\[
 M\le 4K R^{-1}\max_{|y|^2\le K}|b(y,0)|+7M/8 .
\]
This is impossible as $R\to\infty$. Thus $G=0$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{reduction}]
It remains to prove \textup{(i)}$\Rightarrow$\textup{(ii)}. Under the assumptions of Section~3, let $\B$ be the Lie subalgebra of all elements of $E$ which commute modulo $I$ with $F$ and every element of $J$ and $W$. Since $E$ is generated by $L$ and the observations, to place $[E,E]$ in $\B$ it will suffice to show that $\B$ contains the observations and is preserved by $\ad L$.

To verify the first assertion, write an observation $h$ as $Dh+(h-Dh)$. The first summand is linear in $y$ and thus belongs to $I$ by Lemma~\ref{rad}, while the second is a highest vector of weight zero and hence commutes with $F$. It also commutes with $J$, whose elements are multipliers. Finally, since every element of $W$ has order at most one, its bracket with $h-Dh$ is a multiplier of weight one and so belongs to $I$ by Section~3. This places $h$ in $\B$.

Since $\ad C$ annihilates $F$ and preserves $J$ and $W$ by the weight decomposition and Lemma~\ref{trans}, the Jacobi identity implies $[C,\B]\subset\B$. On the other hand $L-C=B+Q-F$ with $B\in W$ and $Q\in J$, whence $[L-C,\B]\subset I\subset\B$. We conclude that $\R L+\B$ is a Lie subalgebra containing all the generators, so it equals $E$ and $[E,E]\subset\B$. In particular $H=[L,e]$ belongs to $\B$ and must therefore commute modulo $I$ with $e\in J$. But $[H,e]=2e$, so that $e$, and hence also $H=[e,F]$ and $F=-[H,F]/2$, lie in $I$. This contradicts the solvability of $I$.
\end{proof}

\section{The observation functions}\label{obs}
\begin{proof}[Proof of Theorem~\ref{main}]
By Theorem~\ref{reduction} we need only exclude a nonaffine observation $h_j$. Choosing a nonzero eigenvalue $\lambda$ of its Hessian as in Section~2, we may write
\[
 h_j(y,z)=\lambda |y|^2/2+h_j(0,z).
\]
Here $\dim y$ need not be maximal. Writing $L=\Delta/2+b\cdot\nabla+V$ after conjugation, we have $b=\nabla\log\rho-f$ and $y\cdot b_y=0$. Applying the formal adjoint to $\rho$, we obtain
\[
 \left(\tfrac12\Delta-b\cdot\nabla+V-\diver b
        +\tfrac12\sum_i h_i^2\right)\rho=0,
\]
since the adjoint of the original operator sends $1$ to $-\sum_i h_i^2/2$.

On $R^2\le |y|^2\le 3R^2$, $|z|\le1$, $R\ge1$, we have uniformly
\[
 |V-\diver b|=O(R^2),\qquad |z\cdot b_z|=O(R).
\]
Indeed, for an operator of weight $w$ the scalar coefficient, the transverse first-order coefficients and the divergence of the first-order part are all homogeneous of degree $w$ in $y$. Scaling from $R=1$ in \eqref{split} thus gives the first estimate, and we gain one power of $R$ in the second because the only term of weight two, $Q$, is a multiplier.

Since $h_j^2$ grows like $R^4$ here, it suffices to bound it by $O(R^2)$ at a single point. To find such a point without estimating derivatives of $\rho$ we compare it with a cutoff.

Put $t=|y|^2/R^2$, $u=1-(t-2)^2$, $v=1-|z|^2$ and $\phi=u^2v^2$. At the positive interior maximum $\gamma$ of $\phi/\rho$, the function $\phi-\gamma\rho$ vanishes with its gradient and has nonpositive Laplacian. Thus the operator annihilating $\rho$ above is nonpositive on $\phi$ there. To estimate the derivative terms, put
\[
 T(w)=|\nabla w|^2+w(\Delta w-2b\cdot\nabla w).
\]
Then $(\Delta/2-b\cdot\nabla)\phi=v^2T(u)+u^2T(v)$. Since $|\nabla u|^2=16t(1-u)/R^2$, $b\cdot\nabla u=0$ and $|\Delta u|=O(R^{-2})$, we have $T(u)\ge R^{-2}(1-Au)$ for a fixed $A$. Likewise $|\nabla v|^2=4(1-v)$ and the transverse bound give $T(v)\ge1-ARv$ on increasing $A$. Since $1-s\ge-s^2$, the derivative terms are bounded below by $-A^2(R^{-2}+R^2)\phi$. Dividing by $\phi$ at the maximum yields $\sum_i h_i^2=O(R^2)$, whereas $|h_j|\ge|\lambda|R^2/2-O(1)$ throughout the region. Thus every observation is affine and Theorem~\ref{reduction} applies.
\end{proof}

\section{A geometric question in filtering}\label{geometry}
Let $(M,g)$ be a complete connected Riemannian manifold without boundary. For a smooth vector field $f$ and smooth real observations $h_j$, form the estimation algebra as in Section~1, now with
\[
 L\varphi=\tfrac12\Delta_g\varphi-\diver_g(\varphi f)
          -\tfrac12\sum_j h_j^2\varphi .
\]
\emph{If the estimation algebra is finite dimensional, must the covariant Hessian $\nabla_g^2u$ vanish for every multiplier $u$?}

For closed $M$, Kang, Salmon and Yau \cite[Theorem~9 of the preprint]{KSY} have shown that any nonconstant observation makes the algebra infinite dimensional. If all observations are constant, they commute with $L$ and the only multipliers are constants.

On a possibly noncompact manifold, the same authors \cite[Theorem~12]{KSY} exclude a scalar observation with a gradient trajectory joining two distinct critical points. The general question for complete noncompact manifolds remains open here. Although $[[L,u],v]=\langle\nabla u,\nabla v\rangle_g$ still holds, the Euclidean proof uses a single orthogonal change of coordinates to diagonalize the Hessian of a quadratic multiplier everywhere.

For a rigid body rotating about a fixed point, the space of orientations is $\mathrm{SO}(3)$. The closed manifold theorem already rules out finite-dimensional closure for any nonconstant measurement of orientation in this model.

On a complete noncompact manifold a positive answer would force $\nabla u$ to be parallel, so that $R(X,Y)\nabla u=0$ for all tangent vectors $X,Y$. In particular, if the state space admits no nonzero parallel vector field, even one nonconstant observation would rule out finite-dimensional closure. On $\R^3\times\mathrm{SO}(3)$ with the product metric, the proposed extension would allow only affine dependence on position and no dependence on orientation, since the restriction to any complete geodesic in the rotation factor would be bounded and affine.

Neither the Euclidean theorem nor the proposed extension gives a lower bound on the memory needed to approximate the conditional law to a prescribed accuracy.

\section*{Formalization in Lean}
The Lean sources for the Euclidean results are available at
\begin{center}
\url{https://github.com/adambetka2/solved-conjectures}
\end{center}
in the directory \texttt{conjectures/solved/mitter-conjecture/lean/WeakMitter/}.

In the namespace \texttt{WeakMitter}, the declarations
\href{https://github.com/adambetka2/solved-conjectures/blob/270d39556218b4d6cf861369feaf9d9f34779646/conjectures/solved/mitter-conjecture/lean/WeakMitter/Observation.lean#L120}{\texttt{weak\_mitter}} and
\href{https://github.com/adambetka2/solved-conjectures/blob/270d39556218b4d6cf861369feaf9d9f34779646/conjectures/solved/mitter-conjecture/lean/WeakMitter/AffineMultipliers.lean#L18}{\texttt{mitter}} prove the weak and strong conjectures, respectively.
For the implication \textup{(i)}$\Rightarrow$\textup{(ii)} in Theorem~\ref{reduction}, see the declaration
\href{https://github.com/adambetka2/solved-conjectures/blob/270d39556218b4d6cf861369feaf9d9f34779646/conjectures/solved/mitter-conjecture/lean/WeakMitter/Reduction.lean#L82}{\texttt{Model.affine\_of\_observations}}. The equivalence of the two conjectures is
\href{https://github.com/adambetka2/solved-conjectures/blob/270d39556218b4d6cf861369feaf9d9f34779646/conjectures/solved/mitter-conjecture/lean/WeakMitter/Reduction.lean#L97}{\texttt{mitter\_equivalence}}.

From the root of a fresh clone, build the proof at
\href{https://github.com/adambetka2/solved-conjectures/tree/270d39556218b4d6cf861369feaf9d9f34779646}{revision \texttt{270d3955}} as follows.
\begin{verbatim}
git checkout --detach 270d39556218b4d6cf861369feaf9d9f34779646
sh scripts/bootstrap.sh WeakMitter
lake build WeakMitter
\end{verbatim}
The \href{https://github.com/adambetka2/solved-conjectures/blob/270d39556218b4d6cf861369feaf9d9f34779646/conjectures/solved/mitter-conjecture/docs/verification.md}{verification record} gives the axiom and kernel checks.

\section*{Use of artificial intelligence}
The author directed the research. OpenAI Codex (GPT-6.3 Astra) assisted with the mathematical argument and its Lean formalization, reviewed the literature and drafted the manuscript.

\setlength{\parskip}{0pt}

\end{document}